%% file: main.tex
\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX\usepackage[T1]{fontenc}\fi
\ifXeTeX\usepackage{fontspec}\fi
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=0.84in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Maximum spanning-tree counts of K4-free graphs of diameter three}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We answer the \(K_4\)-free, diameter-three, order \(n\ge6\) slice
of Problem 6.1 in Damnjanovi\'c, Maccarello and Ran\dj elovi\'c.
A unique maximizing isomorphism type is obtained from a balanced
complete tripartite core of order \(n-2\) by adding two nonadjacent
vertices whose neighborhoods partition the core. The smallest core
part is split between these endpoints in the prescribed manner,
and the total neighborhoods are as balanced as possible. We give
an exact formula and classify all parameter ties. A shifted
Laplacian determinant and a Schur complement separate the attachment
penalty from the core; an established moment inequality and Tur\'an
equality force the balanced core. A possibly infeasible supergraph
provides the necessary bound for uncovered vertices. Exact bounded
checks and a separate mathematical review corroborate the paper proof;
the full general problem is not addressed.
\end{abstract}

\section{Statement}
Damnjanovi\'c, Maccarello and Ran\dj elovi\'c~\cite[Problem 6.1,
p.~21]{source} ask for the maximum number of spanning trees and
all extremal graphs for a given forbidden clique order at least four,
diameter at least three, and order at least diameter plus one.
Their main theorem treats the triangle-free case; their Section 6
addresses diameter two. Earlier bipartite results include
Xu, Damnjanovi\'c and Xu~\cite{bipartite}. We treat the specified
\(K_4\)-free, diameter-three slice only. The diameter pertains to the
host graph, and the count \(\tau\) counts individual spanning trees
of a fixed host, not their automorphism orbits.

\begin{theorem}
Let \(n\ge6\) be an integer and consider connected finite simple
undirected \(K_4\)-free graphs of order \(n\) and diameter exactly
three. Put
\[
 \begin{gathered}
 m=n-2,\quad M=m+1,\quad P=\lfloor m^2/4\rfloor,\\
 r=\lfloor m/3\rfloor,\quad p=\lfloor(m-r)/2\rfloor,\quad
 q=m-r-p,\quad u=\lceil m/2\rceil-p,\\
 F_0=M^2(M-p)^{p-1}(M-q)^{q-1}(M-r)^{r-1}.
 \end{gathered}
\]
The maximum number of spanning trees is
\[
 \boxed{\displaystyle
 \tau_{\max}=\frac{F_0}{M}
 \left(P-\frac{u(r-u)}{M-r}\right).}
\]
Exactly one isomorphism type attains it: start with the complete
tripartite graph of part sizes \(p,q,r\), add nonadjacent vertices
\(x,y\), join \(x\) to the entire \(p\)-part and \(u\) vertices
of the \(r\)-part, and join \(y\) to the remaining core vertices.
Coincident part sizes still each contribute their factor to \(F_0\).
\end{theorem}

\section{Diametral endpoints and saturation}
Fix any pair \(x,y\) at distance three in an eligible graph \(G\).
Let \(H=G-\{x,y\}\), \(A=N_G(x)\), \(B=N_G(y)\), and
\(C=V(H)\setminus(A\cup B)\).
The first two sets are nonempty and disjoint, with at least one
edge between them. Each induces a triangle-free graph. The core
\(H\) need not be connected.

For the fixed pair \(x,y\), call an edge addition legal if it
preserves both \(K_4\)-freeness and the distance \(d(x,y)=3\).
Saturation here means that no such addition exists for this pair.

An absent edge inside \(H\) is legal exactly when its endpoints'
common neighborhood in the \emph{host} contains no edge: that edge
would complete a new \(K_4\); no core-edge addition lowers
the \(x,y\) distance below three. An absent edge \(xz\) to
a core vertex is legal exactly when \(z\in C\) and its neighbors
in \(A\) are independent; the test for \(y\) is symmetric.
Adding \(xy\) is illegal. A legal addition preserves diameter
exactly three because distances cannot increase and the marked
pair stays at three. Every legal new edge strictly increases
the tree count by adding it to an old tree and dropping an old
edge on the resulting cycle, giving a previously absent tree.
Thus a maximizer is saturated. The arguments below do not
assume that an uncovered vertex can be legally attached.

Write \(T\) for the balanced complete tripartite core on \(m\)
vertices. When \(H=T\) and \(C\) is empty, each endpoint
sees at most two parts (otherwise it sees a triangle).
Because their supports cover three parts, at most one part
is shared and each gets at least one whole part.
With no sharing, designate one of the two parts on the same
side as the trivially split one. After exchanging endpoints if
necessary, let \(h\le k\) be the two whole part sizes assigned
to \(x,y\), and \(s\) the remaining part, split \(t,s-t\)
to those endpoints. Conversely every such split with \(0\le t\le s\)
is eligible. The core has diameter two and no four-clique.
The two whole parts give a length-three path from \(x\) to \(y\),
which are nonadjacent and share no neighbors. Through its whole
part either endpoint is within two steps of all core vertices,
including trivial splits. This also makes \(x,y\) the unique
diametral pair of the constructed graph.

\section{A bound from the endpoint cofactor}
Put \(K=I+L_H\) and \(F(H)=\det K\), with \(L_H\) the ordinary
combinatorial Laplacian. First take \(C=\varnothing\), let
\(a=|A|,\ b=|B|\) and \(w=1_A\) be the column indicator vector.
Deleting the row and column of \(y\) in the matrix-tree cofactor
retains every original degree. The remaining diagonal blocks
are \(a,K\) and the off-diagonal blocks are \(-w^\top,-w\).
The matrix-tree theorem and a Schur complement give
\[
 \tau(G)=F(H)(a-w^\top K^{-1}w).
\]
The shift makes \(K\) positive definite even for disconnected \(H\).
Its eigenvalue on constants is 1, and \(K\preceq MI\)
by the complement identity \(L_H+L_{\overline H}=mI-J\),
where \(J\) is the all-ones matrix.
The squared lengths of the constant and centered projections of
\(w\) are \(a^2/m,ab/m\). Hence
\begin{equation}
 \tau(G)\le F(H)\left(a-a^2/m-ab/(mM)\right)
 =F(H)ab/M\le F(H)P/M .
 \label{eq:covered}
\end{equation}
This bound does not require triangle-free endpoint neighborhoods.

If \(C\ne\varnothing\), add \(yz\) for all \(z\in C\) to obtain \(G^+\).
This is a relaxation: the new graph may contain \(K_4\).
Its core is unchanged, its endpoint neighborhoods cover it,
and \eqref{eq:covered} applies. Fix one \(z\in C\) and let
\(Q\) be the positive definite matrix-tree cofactor deleting
\(y\) from \(G^+\). Removing \(yz\) subtracts 1 from
entry \(zz\). The determinant lemma and Cauchy--Schwarz yield
\begin{equation}
 \begin{split}
 \tau(G)&\le\tau(G^+-yz)
    =\tau(G^+)\bigl(1-(Q^{-1})_{zz}\bigr)\\
 &\le\tau(G^+)(1-1/Q_{zz})\le\tau(G^+)(1-1/M).
 \end{split}
 \label{eq:uncovered}
\end{equation}
Indeed \(Q_{zz}\le n-1=M\) and \(Q_{zz}(Q^{-1})_{zz}\ge1\).
No assertion that the filling is a legal edge addition is used.
For instance, the independent audit verifies a saturated graph
with core parts \(\{0\},\{1,2\},\{3,4\}\) and
\(A=\{1,3\},B=\{2,4\}\), at order seven. Either edge to 0 creates
a four-clique. The graph has 288 trees and the infeasible
filled graph has 528. This illustrates why the relaxed bound
is essential.

For \(H=T\), the two centered part-constant directions have
\(K\)-eigenvalue \(M\); within a part of size \(j\), the zero-sum
directions have eigenvalue \(M-j\) with multiplicity \(j-1\).
Thus \(F(T)=F_0\). In the covered split with full sizes \(h,k\)
and split size \(s\), only the split part contributes a
within-part component of \(w\) with squared norm \(t(s-t)/s\).
Its extra inverse cost is that norm times
\(1/(M-s)-1/M\). Accounting for it in \eqref{eq:covered} yields
the exact equation
\begin{equation}
 \tau(G)=\frac{F_0}{M}
 \left[(h+t)(k+s-t)-\frac{t(s-t)}{M-s}\right].
 \label{eq:split}
\end{equation}

\section{Excluding any other core}
Suppose \(H\) is \(K_4\)-free and not isomorphic to \(T\).
Let \(R=\overline H\), \(R_0=\overline T\), both on \(m\) vertices.
Tur\'an's theorem including its equality case implies that
\(R\) has at least one more edge than \(R_0\).
Use the established Laplacian moment inequality of Petingi
and Rodr\'iguez~\cite{petingi}, also stated as Lemma 4
of Romero and Petingi~\cite{romero}: for integer \(\ell\ge1\),
with \(d_i\) the degrees of \(R\),
\[
 \operatorname{tr}L_R^\ell\ge
 \sum_i d_i(d_i+1)^{\ell-1}.
\]
For completeness, take an orthonormal eigenbasis \(v_j\) of
\(L_R\) with eigenvalues \(\mu_j\). For \(d_i>0\), the weights
\(\mu_jv_j(i)^2/d_i\) sum to one and their mean eigenvalue is
\((L_R^2)_{ii}/d_i=d_i+1\).
For \(\ell\ge2\), Jensen's inequality for the power \(\ell-1\)
gives the claimed diagonal bound, with \(\ell=1\) immediate.
Isolates contribute zero. For a union of cliques equality follows
from the clique spectra.

The function \(d(d+1)^{\ell-1}\) is increasing and convex on the
nonnegative reals by its polynomial expansion. Reduce the degrees
as integers to the degree sum of \(R_0\), then transfer units
from larger to smaller entries whenever their difference is at
least two. Neither operation increases the sum. The terminal
multiset is precisely the degrees of \(R_0\), differing by
at most one. No graphical realization of intermediate lists is
required. Every moment is at least that of \(R_0\), and the first
moment has excess at least two.

Since every eigenvalue of \(L_R\) lies in \([0,m]\) and \(m<M\),
the complement identity gives on the centered subspace
\(K=MI-L_R\). Its constant eigenvalue is 1, so
\[
 \log F(H)=(m-1)\log M
 -\sum_{\ell\ge1}\frac{\operatorname{tr}L_R^\ell}{\ell M^\ell}.
\]
The series is absolutely convergent by the scalar logarithm
expansion, including zero eigenvalues. Subtracting the formula
for \(T\) proves
\begin{equation}
 F(H)\le F_0e^{-2/M}\le F_0\frac{M}{M+2}
             \le F_0(1-1/M).
 \label{eq:core}
\end{equation}
For \(H=T\) we have equality \(F(H)=F_0\), so
\(F(H)\le F_0\) holds for all cores under consideration.

The candidate in Theorem 1 is feasible: \(2u-r=(m\bmod2)+(q-p)\)
lies between 0 and \(r\), by parity and \(q-p\le1\)
(the case \(r=1\) forces that sum to be 1).
Its two neighborhood sizes have product \(P\). Its penalty
from \(P\) in the brackets of \eqref{eq:split} satisfies
\[
 \frac{u(r-u)}{M-r}\le\frac{r^2}{4(M-r)}
 \le \frac{m}{24}<\frac{P}{M}.
\]
Here \(r\le m/3\), \(M-r>2m/3\),
\(P\ge m(m-1)/4\), and \(m\ge4\).
The candidate strictly exceeds
\(F_0(P/M)(1-1/M)\).
Consequently \eqref{eq:covered}--\eqref{eq:core}
strictly exclude every core other than \(T\) and every
nonempty \(C\), with no lost equality case.
\input{attachments.tex}

\section*{Lean formalization}
Sixteen Lean statements verify the attachment optimization, degree and cofactor block identities for a covered host, positivity of the shifted Laplacian, and its Schur determinant identity. The complete extremal spanning-tree theorem is not formalized. The exact checked source is available in the \href{https://github.com/ZackaryLoevseth/q47-spanning-tree-cofactor-lean/tree/29314ceeb8f606fa5980a35ea636b2eb7a4e1724}{public Lean companion repository}; the corresponding \href{https://github.com/ZackaryLoevseth/q47-spanning-tree-cofactor-lean/actions/runs/52141252272}{mechanical verification workflow} is independently recorded. The Solution declarations were compiled with Lean 4.37.0-rc1 and use only standard Lean axioms.

\end{document}

%% file: attachments.tex
\section{Attachment optimization and all ties}
For the remaining graphs fix split size \(s\) and use the ordered
whole sizes \(h\le k\) as in Section 2. Put
\[
 D=M-s=h+k+1,\quad \delta=k-h\in\{0,1\},\quad
 \epsilon=m\bmod2,\quad z=2(h+t)-m.
\]
Then \(2t-s=z+\delta\); the parity of \(z\) is fixed.
Four times \(D\) times the bracket in \eqref{eq:split} is
\[
 Dm^2-s^2+\delta^2+2\delta z-(h+k)z^2.
\]
The value \(z=\epsilon\) is feasible, because \(\epsilon+\delta\)
has parity \(s\) and is at most \(s\).
The score there minus that at any parity-compatible \(z\) is
\[
 (z-\epsilon)\bigl[(h+k)(z+\epsilon)-2\delta\bigr].
\]
For \(z>\epsilon\) both factors are positive, since
\(z+\epsilon\ge2\) and \(h+k\ge2\). For \(z<\epsilon\)
the first is negative and the second nonpositive; equality is
possible only at \(z=-\epsilon,\delta=0\).
The additional choice (when \(\epsilon=1\)) exchanges endpoints
and the equal whole parts. Hence the optimal product is \(P\).
At fixed \(s\), the penalty to minimize is
\[
 \frac{s^2-(\epsilon+\delta)^2}{4(M-s)}.
\]
The complete split-size comparison for the balanced core is
\begin{center}
\begin{tabular}{lll}
\toprule
Core order & choices \((s,\delta)\)& comparison\\
\midrule
\(3r\)&\((r,0)\)&one size\\
\(3r+1\)&\((r,1),(r+1,0)\)&larger size worse\\
\(3r+2\)&\((r,0),(r+1,1)\)&larger size no better\\
\bottomrule
\end{tabular}
\end{center}
In the second row the larger size has strictly greater numerator
and smaller denominator. In the third, its numerator increases
by \(2(r-\epsilon)\ge0\) and its denominator decreases.
The only tie is \(r=\epsilon=1\), i.e. \(m=5,n=7\), when both
numerators vanish. The three winning parameter records with
\(h\le k\) are \((1,2,2,2),(2,2,1,0),(2,2,1,1)\) in
\((h,k,s,t)\) order. Each puts an entire two-vertex part on
one side alone, and the other two parts on the other side,
giving the same graph by swapping endpoints and permuting parts.
The boundary choices \(t=0,s\) are allowed throughout.

The winning choice is \(s=r,h=p,k=q,t=u\).
Permutations of equal parts, vertices within a part and endpoints
account for all remaining ties, so this determines a single
isomorphism class. Equation \eqref{eq:split} gives Theorem 1.

\section{Bounded checks and separate audit}
The frozen author replay compared two exact counts for orders
6 through 8, totaling 3,736 eligible classes. It checked
160,643 possible marked-pair additions and reconciled 265
split descriptions with 175 allocations through order 30.
Two counting approaches used unlabelled graph6 input with
integer Laplacian cofactors, and independent finite generation
and tree counting. The separate automated mathematical audit
independently checked the paper proof, its strict gap and all
attachment ties. It also gave the following extended finite
census, with one winning class at every listed order.
The last two columns restrict the marked diametral pair, not
unmarked graph classes.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(n\)&Eligible types&Maximum&Runner-up&Best \(H\not\cong T\)&Best \(C\ne\varnothing\)\\
\midrule
6&37&60&55&36&24\\
7&284&576&552&360&320\\
8&3415&7700&7000&5055&4300\\
9&64961&86400&85200&61200&54900\\
\bottomrule
\end{tabular}
\end{center}
The independent host census adjoins a vertex of degree at most
the new graph's average, canonicalizes by degree and neighbor-degree
histograms with tied-order search, and verifies
\(\sum_G n!/|\operatorname{Aut}G|=2^{\binom n2}\) across all
graph types. It counts spanning trees of each subset \(S\)
of size at least two via unordered nonempty bipartitions
\(S=A'\sqcup B'\): sum
\(\tau(A')\tau(B')e(A',B')\), divided by \(|S|-1\).
The recurrence counts spanning trees with a marked edge,
each cut uniquely recovering the two trees; singleton count is
one. This is independent of Laplacian cofactors and author code.

A separate marked checker enumerates every labeled core on
\(m=4,\ldots,7\) including disconnected ones.
For fixed \(1\le a\le b,\ a+b\le m\), it uses consecutive
blocks \(A,B,C\) and multiplies by \(m!/(a!b!c!)\), doubled when
\(a<b\) to count both orientations. All core masks are scanned;
no division by core automorphisms occurs.
A two-step and one-step closed-neighborhood intersection test
checks diameter, and signed row expansion computes exact integer
cofactors. Both scans agree on the counts
\(1,358,\ 79,320,\ 8,172,776,\ 1,486,021,026\) of labeled
eligible hosts at the four orders with one specified ordered
diametral pair; multiplying by \(n(n-1)\) reconciles them with
the first scan's orbit-weighted ordered-pair totals.
Both programs also ran with undefined-behavior checks.
The separate attachment-only sweep covers 1,055,714 descriptions
with repetitions for \(4\le m\le1024\) and agrees with
the unique marked type at each order. This sweep does not
enumerate larger arbitrary hosts.

The historical independent replay reproduced the author's archived
stdout byte for byte, both with the original setup and freshly
built nauty 2.8.9. Lean 4.19.0 checked five integer arithmetic
lemmas on polynomial reduction, split feasibility, parity-constrained
imbalance, split-size cross-products and the strict scalar gap.
The recorded axiom lists used standard principles only.
Graph reductions, the matrix-tree and spectral arguments, global
equality and theorem assembly are paper proofs.
No entire-theorem machine proof, human peer review or fresh heavy
replay is claimed. The independent reviewer additionally discussed
stronger core and removal bounds and smaller-order cases; those
separate additions are not asserted here.

\section{Prior work and scope}
The source's Theorem 1.3 solves the triangle-free case, in
particular the balanced complete bipartite graph minus one edge
at diameter three. Its Section 6 addresses diameter two, and
its Lemma 3.3 uses related Schur elimination. The moment
inequality and logarithmic determinant comparison are established
tools attributed above, with the 2026 source text historically
checked and the needed moment bound rederived here; the full
2002 article was not accessed in the frozen search.
The contribution considered here is the strict shifted-core
deficit, the uncovered-vertex bound and the exact attachment
optimization for the stated slice.

The all-order theorem here is for \(n\ge6\) only, in the specified graph class. No claim is made for smaller orders, other diameters or forbidden cliques, and the more general Problem 6.1 remains broader.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT was used for mathematical exploration, proof development, exact finite computations and drafting. Separate AI-assisted reviews checked the shifted-core and attachment arguments. The general theorem is established by the analytic proof; the finite checks corroborate it.